\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A geometric formula for suprema of decoupled Gaussian chaoses},
  pdfauthor={Xuyang Peng},pdfkeywords={Gaussian chaos, generic chaining, convex bodies, majorizing measures}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbf E}

\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathfrak T}
\newcommand{\B}{\mathbb B}
\newcommand{\osc}{\mathcal R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\poly}{poly}
\newcommand{\asymset}{\mathrel{\asymp_{\rm inc}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\title{A geometric formula for suprema of\\decoupled Gaussian chaoses}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Given a finite family $T$ of real $m$ by $n$ matrices, we construct a symmetric convex body
$K(T)$ whose Euclidean $\gamma_2$ functional is comparable to
$\E\max_{t\in T}g^\top t h$ for independent standard Gaussian vectors $g,h$.
The construction combines the ellipsoids $(s-t)\B_n$, where $\B_n$ is the
Euclidean unit ball, by Minkowski sums, convex hulls and an intersection
indexed by admissible partition trees.
It gives a single body valid after every linear map on the output space.
The proof uses the sublinearity of a conditional Gaussian width to pass
from direction-dependent trees to their common intersection.
In a span of dimension $r$, at most $5^r$ trees suffice within a factor
two in inclusion. Some families of at most $r^2$ rank-one orthogonal
projections require exponentially many trees even to estimate the width
within a fixed factor. We give finite geometric formulas for mixed moments
in every order. A simultaneous row and column reduction gives a deterministic
$O(1/\eps)$-factor estimate of the original supremum in
$2^{O(|T|^\eps)}$ times a polynomial in the input length, for fixed
$0<\eps\le1$.
\end{abstract}

\section{Introduction}

Let $T$ be a finite nonempty family of real $m$ by $n$ matrices. For
independent standard Gaussian vectors $g\in\R^m$ and $h\in\R^n$ put
\begin{equation}\label{eq:S}
 X_t=g^\top t h,\qquad S(T)=\E\max_{t\in T}X_t .
\end{equation}
Talagrand asks how to estimate $S(T)$ from the geometry of $T$
\cite[\S1.7.14 and \S15.1, especially (15.3)]{Tal}. A natural first
step is to condition on $g=x$. This gives the Gaussian process indexed by
\[
 F_x=\{t^\top x:t\in T\}\subset\R^n .
\]
The majorizing measure theorem then identifies the conditional mean up
to constants. The difficulty is that each $x$ gives a different metric on
the labels. A partition which works well for one projection may have
large cost in another.

We give a geometric construction that keeps this freedom to adapt the
partitions. Each tree produces a convex body whose support function is
the cost of the tree in the projected metric. We take the intersection
of these bodies. In general the support of an intersection can be strictly
smaller than the minimum of the individual supports. What controls the loss is a common
convex lower bound supplied by the conditional Gaussian mean itself.
The construction uses the relative positions of the difference ellipsoids
in one Euclidean space. For two families on $N$ labels with identical
laws of corresponding increments, the largest possible ratio of the
expected maxima has order $\sqrt{\log N}$. Section~\ref{sec:proof}
gives the example and Corollary~\ref{cor:laws} proves optimality.

\subsection{The construction and main results}

Write $\B_j$ for the Euclidean unit ball in $\R^j$.
For a bounded pseudometric space $(U,d)$, use nested partitions
$\A_j$ of $U$ with $\A_0=\{U\}$ and $|\A_j|\le 2^{2^j}$ for $j\ge1$.
Such sequences are called admissible. Write $\A_j(u)$ for the cell
containing $u$, and set, for $\alpha=1,2$,
\begin{equation}\label{eq:gamma}
 \gamma_\alpha(U,d)=
 \inf_{\A}\sup_{u\in U}\sum_{j\ge0}2^{j/\alpha}\diam_d\A_j(u).
\end{equation}
We omit the metric for Euclidean distance. Put $N=|T|$, fix any integer
$L\ge1$ with $2^{2^L}\ge N$, and let $\T(T)$ be the set of all admissible
partition trees on $T$ through level $L$, with singletons at $L$.
This set of trees is finite and independent of the choice of metric.

For a nonempty $C\subset T$ define
\begin{equation}\label{eq:D}
 D(C)=\conv\bigcup_{s,t\in C}(s-t)\B_n .
\end{equation}
For each tree take the Minkowski sum of the weighted bodies along each
path, then the convex hull over all paths. Intersecting over trees gives our body $K(T)$.
\begin{equation}\label{eq:body}
 \begin{aligned}
 K_{\A}&=\conv\bigcup_{t\in T}
 \left(\sum_{j=0}^{L-1}2^{j/2}D(\A_j(t))\right),\\
 K(T)&=\bigcap_{\A\in\T(T)}K_{\A}.
 \end{aligned}
\end{equation}
These compact symmetric convex sets all contain $D(T)$ and lie in
\[
 E=\sum_{s,t\in T}\im(s-t), \qquad r=\dim E .
\]
We use the word body relative to the span. The data
$(s-t)(s-t)^\top$, with the pairs labelled and the output coordinates
held fixed, determine every set in \eqref{eq:body}.

We write $a\lesssim b$ when $a\le Cb$ with an absolute constant $C$,
and $a\asymp b$ for the two inequalities. A subscript indicates permitted
dependence. For a compact set $U$ write
$h_U(x)=\max_{u\in U}\ip{x}{u}$, $w(U)=\E h_U(G)$ for standard Gaussian
$G$ in its ambient space, and $\rad(U)=\max_{u\in U}\norm{u}_2$.

\begin{theorem}[Geometric formula]\label{thm:main}
For every $T$ and every linear map $A:\R^m\to\R^l$,
\begin{equation}\label{eq:main}
 \boxed{\quad S(AT)\asymp\gamma_2(AK(T)).\quad}
\end{equation}
The constants are uniform in $L,T,A$ and all dimensions.
One can also replace $\B_n$ throughout \eqref{eq:D} by any symmetric
polytope $P$ with $\frac12\B_n\subseteq P\subseteq\B_n$. If $V_P(T)$ is
the vertex set of the resulting intersection, then
$S(AT)\asymp\gamma_2(AV_P(T))$.
\end{theorem}

Thus the formula for $A=I$ uses two finite partition operations in its
polytopal version. The assertion for general $A$ means that the same
construction answers all subsequent linear queries, including singular
ones. We will also use $D(T)$ together with $K(T)$ to describe all mixed
moments of the range.

For a nonempty $\F\subseteq\T(T)$ write
$K_{\F}=\bigcap_{\A\in\F}K_{\A}$. The next result quantifies the cost of
using the original tree bodies.
\begin{theorem}[Number of trees]\label{thm:count}
Suppose $r\ge1$.
\begin{enumerate}
\item For $0<\delta<1$ there is a choice of at most $(1+2/\delta)^r$
trees for which $K(T)\subseteq K_{\F}\subseteq(1-\delta)^{-1}K(T)$.
\item For arbitrarily large $r$ there are families of at most $r^2$
rank-one orthogonal projections on $\R^r$ with the following property.
For every fixed $B>0$, on all sufficiently large members of this sequence,
\[
 w(K_{\F})\le B S(T) \quad\Longrightarrow\quad
 |\F|\ge\exp(c_B r)
\]
for some $c_B>0$.
\item Allowing arbitrary family sizes, for integer $M$ with
$\log^2(er)\le\log M\le r$,
\begin{equation}\label{eq:count}
 \sup_{T:\,\dim E=r}\,
 \min_{1\le|\F|\le M}\frac{w(K_{\F})}{S(T)}
 \asymp \sqrt{\frac{r}{\log M}} .
\end{equation}
\end{enumerate}
\end{theorem}
Here and below $\log$ is natural unless a base is specified.
The lower bounds concern the width of the actual intersection.
They allow the supporting point to be constrained by several trees at once.

The constructive results in the appendices give two ways of controlling
the size of the calculation. With rational input of bit length $B_{\rm in}$
we can construct comparable rational polytopes for $K(T)$ and $D(T)$
and select a list of trees in $2^{O(r)}\poly(B_{\rm in})$ bit operations.
For a different dependence on the size of the input, we choose a few
directions simultaneously on the left and the right. After removing
them, the residual has operator diameter at most $C S(T)/\log(ek)$
for $k$ directions on each side. This leads to the following estimate.

\begin{theorem}[Deterministic estimation]\label{thm:algorithm}
For every integer $1\le k\le N$, a deterministic algorithm on rational
input returns a number $U$ with
\[
 S(T)\le U\le C\frac{\log(eN)}{\log(ek)}S(T)
 \quad\text{in}\quad 2^{O(k)}\poly(B_{\rm in})
 \quad\text{bit operations}.
\]
In particular for fixed $0<\eps\le1$ one obtains an $O(1/\eps)$-factor
estimate in $2^{O(N^\eps)}\poly(B_{\rm in})$ bit operations.
\end{theorem}

\subsection{Relation to previous work}

The canonical distances for individual increments are
$d_2(s,t)=\norm{s-t}_{\HS}$ and $d_\infty(s,t)=\norm{s-t}_{\op}$,
the Hilbert--Schmidt and operator distances. Talagrand
\cite[Theorems 15.1.4 and 15.1.5]{Tal} proves
\begin{equation}\label{eq:classical}
 \begin{aligned}
 S(T)&\lesssim \gamma_2(T,d_2)+\gamma_1(T,d_\infty),\\
 \gamma_2(T,d_2)&\lesssim S(T)+\sqrt{S(T)\gamma_1(T,d_\infty)}.
 \end{aligned}
\end{equation}
The first bound has a matching reverse inequality for diagonal families
\cite[discussion after (15.17)]{Tal}. On the operator unit ball of
square matrices of size $n$, the mean is of order $n$ and the
$\gamma_1$ term has order $n^2$. Talagrand also describes estimates by
products of convex sets and by chaining the operators defining a family of
squared norms \cite[Proposition 15.1.18 and Theorem 15.1.19]{Tal}.
The latter method originates in work of Krahmer, Mendelson and Rauhut
\cite{KMR}. Hu and Simchi-Levi \cite[Corollary 5.4]{HuSL} give
simultaneous pointwise upper bounds for decoupled quadratic chaos.
For canonical processes with independent coordinates, see Hu, Wang
and Wu \cite{HWW}. The entries of $gh^\top$ share factors.

Two specific questions in \cite[\S15.1]{Tal} concern a packing lower
bound and an ellipsoid union. Bednorz, Martynek and Meller
\cite[Theorem 1.1]{BMMs} prove the operator-norm Sudakov minoration
asked for in Problem~15.1.16. We use it in Appendix~\ref{sec:reduction}
to sharpen a worst-case estimate for the reduction and deduce
Corollary~\ref{cor:laws}.
Their Gaussian chain rule argument \cite[Theorem 1.1]{BMMh} bounds an
ellipsoid-union width in terms of parameters including an absolute
chaos supremum. Zhao \cite[Theorem 2.2]{Zhao} constructs admissible
partitions for the ellipsoid union in Problem~15.1.22.
Our starting point is the broader question at (15.3) of \cite{Tal}.
We use an ellipsoid union at each cell. A common body contained in
every tree gives the lower estimate for the width of the intersection.
Choosing a minimizing tree in each direction gives the upper estimate.

For a single scalar chaos, Lata{\l}a \cite{Lat} gives two-sided moment
estimates in terms of tensor partition norms. In the Banach-valued
setting, Adamczak, Lata{\l}a and Meller \cite[Introduction]{ALM}
explain how iterating the Gaussian moment formula leaves expectations
of suprema. Zhao's partition moment estimate
\cite[Theorem 1.1]{Zhao} retains the expected norm in the empty
partition term. Our iteration in Section~\ref{sec:higher} uses a
geometric operation for that mean as well as for the radius. It yields
coefficients independent of the moment exponents, with a separate
exponent allowed for each Gaussian vector.

The algorithmic theory of Gaussian suprema includes the deterministic
approximation of $\gamma_2$ by Ding, Lee and Peres \cite[\S3.3]{DLP}
and the convex program and tree rounding of Borst, Dadush, Olver
and Sinha \cite{BDOS}. Meka \cite[Theorems 1.2 and 2.1]{Meka} gives
a deterministic approximation scheme for expected absolute maxima
of finite Gaussian processes
and an oblivious estimator for Gaussian averages of seminorms.
In particular, once the conditional mean is recognized as a seminorm,
the latter estimator at fixed accuracy can be combined with a
constant-factor evaluation of that mean to estimate $S(T)$ in
the seminorm oracle model with $2^{O(r)}$ queries. Indeed, on $E$ a
nonzero seminorm can be normalized to have Gaussian mean one.
Its Lipschitz constant is then bounded by $\sqrt{\pi/2}$ by testing
a norming linear functional. The estimator in \cite[Theorem 4.1]{Meka}
is independent of this normalization and has positive weights, so
constant-factor query errors are harmless. Our construction in
Appendix~\ref{sec:compute} outputs sets and trees that preserve all
directions. Theorem~\ref{thm:algorithm} uses the size of $T$
to decide how many directions to retain.

\section{From conditional widths to a fixed body}\label{sec:proof}

The Gaussian majorizing measure theorem in the partition convention
\eqref{eq:gamma} gives absolute constants $a,b>0$ such that
\begin{equation}\label{eq:MM}
 a w(U)\le\gamma_2(U)\le b w(U)
\end{equation}
for every nonempty compact Euclidean set $U$
\cite[Definitions 2.7.1 and 2.7.3, Theorem 2.10.1]{Tal}.
The process here is the continuous linear Gaussian process on $U$.
Only finite sets are needed for the polytopal version of
Theorem~\ref{thm:main}.

\begin{lemma}[Directional estimate]\label{lem:dir}
There is a symmetric convex body $Q$ in $E$ with
\begin{equation}\label{eq:Q}
 h_Q(x)=w(F_x)=\E_h\max_{t\in T}\ip{x}{t h}.
\end{equation}
For every $x\in\R^m$ one has
\begin{equation}\label{eq:dir}
 a h_Q(x)\le h_{K(T)}(x)
 \le \min_{\A\in\T(T)} h_{K_{\A}}(x)
 =\gamma_2(F_x)\le b h_Q(x).
\end{equation}
\end{lemma}

\begin{proof}
The support of $D(C)$ at $x$ is the diameter of
$\{s^\top x:s\in C\}$. Taking supports in \eqref{eq:body} therefore gives
\[
 h_{K_{\A}}(x)=
 \max_{t\in T}\sum_{j=0}^{L-1}2^{j/2}
 \diam\{s^\top x:s\in\A_j(t)\}.
\]
On a finite metric space one can replace the partitions by singletons
as soon as the budget allows it. Partitions of $F_x$ pull back to
partitions of $T$ with the same costs, splitting all remaining fibres
at level $L$. Conversely, restrict partitions of $T$ to a transversal
of the fibres and discard the empty cells. Diameters can only decrease.
This proves the equality in \eqref{eq:dir} even when the projection
identifies labels.

The last expression in \eqref{eq:Q} is sublinear in $x$ and even by
Gaussian symmetry. It is finite and continuous, so is the support of
a compact symmetric convex set $Q$. For example, take the linear
functionals bounded above by this sublinear function and use
Hahn--Banach at each $x$. The support vanishes precisely on $E^\perp$,
since two distinct projected points already have positive width.

By \eqref{eq:MM}, $a h_Q\le\min_{\A} h_{K_{\A}}\le b h_Q$.
In particular $aQ$ lies in \emph{each} $K_{\A}$, hence in their
intersection. In the opposite direction inclusion gives
$h_{K(T)}\le\min_{\A}h_{K_{\A}}$. These two arguments give
\eqref{eq:dir}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:dir} gives $a Q\subseteq K(T)\subseteq b Q$.
Apply $A$ to these inclusions and use
\[
 w(AQ)=\E_g h_Q(A^\top g)=\E_{g,h}\max_{t\in T}g^\top A t h=S(AT).
\]
Equation~\eqref{eq:MM} gives \eqref{eq:main}.
For the polytope construction let $K_P(T)$ denote the intersection.
Monotonicity and homogeneity under a common dilation give
$\frac12 K(T)\subseteq K_P(T)\subseteq K(T)$.
Moreover $w(AK_P(T))=w(AV_P(T))$. Apply the finite form of
\eqref{eq:MM} to the latter set.
\end{proof}

For an explicit polytope take the convex hull of
$\B_n\cap (2n)^{-1}\mathbb Z^n$. Rounding the coordinates of $3u/4$
for a unit vector $u$ incurs Euclidean error at most $1/(4\sqrt n)$.
The resulting point is in the ball and has inner product at least
$1/2$ with $u$. This proves the required inclusions by separation.

\subsection{Two ways to use the direction variable}

First, let $T,U$ have the same output dimension, possibly with different
input dimensions. The best constant in $S(AT)\le C S(AU)$ over all $A$
is comparable to the least $C$ with $K(T)\subseteq C K(U)$.
In fact the exact constant for the means is the inclusion constant for
the two $Q$ bodies. Sufficiency follows by taking widths, and necessity
by testing a single row $A=x^\top$ in \eqref{eq:Q}.
The constants can be infinite if the spans are incompatible.

Second, consider a finite operator-norm $1/2$-net $T$ of the operator
unit ball from $\R^n$ to $\R^m$, with centers in that ball. For
$x\ne0$ and $h\ne0$ the contraction
$x h^\top/(\norm{x}_2\norm{h}_2)$ attains the full supremum at $(x,h)$.
A net point retains at least half its value. Thus
$h_Q(x)\asymp\sqrt n\,\norm{x}_2$ and $K(T)$ lies between two constant
multiples of $\sqrt n\,\B_m$. The formula gives
$S(AT)\asymp\sqrt n\,\norm{A}_{\HS}$, since
$\E\norm{A^\top g}_2\asymp\norm{A}_{\HS}$. For the latter comparison
use Jensen for the upper bound, and apply convexity of the Euclidean
norm to the absolute singular coordinates for the lower bound.

\subsection{Identical increment laws}

Even the singular values of all individual differences can lose a factor of order $\sqrt{\log N}$. In dimension $N+1$ take, for $1\le i\le N$,
\[
 U_i=e_0 e_i^\top+e_i e_0^\top,\qquad V_i=\sqrt2\, e_i e_i^\top .
\]
For $i\ne j$ both $U_i-U_j$ and $V_i-V_j$ have precisely two nonzero
singular values, each $\sqrt2$. Orthogonal invariance therefore gives
identical laws for the two corresponding increments. We can even
mark a common zero by subtracting the first matrix of each family,
which preserves both means.

Conditionally on $g_0,h_0$, the scores $g_0h_i+h_0g_i$ are independent
normals of variance $g_0^2+h_0^2$. Their expected maximum after averaging
is of order $\sqrt{\log N}$. The scores $\sqrt2\,g_i h_i$ of the second
family have expected maximum of order $\log N$. For the upper bound use
$2|g_i h_i|\le g_i^2+h_i^2$. For the lower bound the probability that
both normals at a specified index exceed $\sqrt{(\log N)/2}$ is at
least $cN^{-1/2}/\log N$ for large $N$, by integration of the normal
density over an interval of length $1/\sqrt{\log N}$. With probability
tending to one at least one index succeeds. The negative part of the
maximum has bounded expectation by comparison with the first score.
This argument also gives
\begin{equation}\label{eq:products}
 \E\max_{i\le k}|g_i h_i|\asymp\log(ek)\qquad(k\ge1).
\end{equation}

\section{How many trees are needed?}\label{sec:trees}

All polars in this section are taken in the indicated span.
Every tree body contains $D(T)$ because of the root term. Thus
when $r>0$ they have nonempty interior in $E$. We first give two upper
bounds. The first controls every direction, the second only the width.

\subsection{Selecting trees}

\begin{proof}[Proof of Theorem~\ref{thm:count}(1)]
Put $K=K(T)$ and $U=\bigcup_{\A\in\T(T)}K_\A^\circ$. By the bipolar
theorem $K^\circ=\conv U$. Take a maximal $\delta$-separated subset
$Z$ of $U$ in the norm with unit ball $K^\circ$. Comparing volumes of
disjoint open balls of radius $\delta/2$ with the ball of radius
$1+\delta/2$ gives $|Z|\le(1+2/\delta)^r$. For each $z$ retain one
tree whose polar contains it. Convexifying
$U\subseteq Z+\delta K^\circ$ gives
$K^\circ\subseteq K_{\F}^\circ+\delta K^\circ$. Take supports and
subtract $\delta h_{K^\circ}$ to obtain
$(1-\delta)K^\circ\subseteq K_{\F}^\circ$. Polarizing proves the result.
\end{proof}

\begin{proposition}\label{prop:selection}
For $1\le R\le\sqrt r$ there is a choice of at most
$Cr\exp(CR^2)$ trees with
\[
 w(K_{\F})\lesssim \frac{\sqrt r}{R}S(T).
\]
\end{proposition}
\begin{proof}
Write $\nu=h_{K(T)}$ on $E$, let $G$ be standard Gaussian in $E$ and
put $\mu=\E\nu(G)$. We want points at which $\nu$ is small and whose
symmetric convex hull contains
\[
 L_R= R\B_E\cap\mu K(T)^\circ,
\]
where $\B_E$ is the Euclidean unit ball in $E$. Containment of sets
described by halfspace probabilities in random polytopes is studied,
for example, in \cite{GKKMR}. We give the short argument for this
truncated Gaussian law.

Sample independently from the law of $G$ conditional on $\nu(G)\le3\mu$.
Fix $z\ne0$ and take $y\in L_R$ attaining $h_{L_R}(z)$. The event
\[
 \nu(G)\le2\mu,\qquad \ip{G}{z}>0,\qquad |\ip{G}{y}|\le3R
\]
has probability at least $1/8$ by Markov's inequality, symmetry and the
normal tail bound. Translation by $y$ has density ratio
$\exp(-\ip{G}{y}-\norm{y}_2^2/2)\ge\exp(-3R-R^2/2)$ there. Every
translated point satisfies $\nu\le3\mu$ and has inner product with
$z$ strictly greater than $h_{L_R}(z)$. Thus this open cap has
conditional probability at least $\eta=\exp(-C_1R^2)$.

Take $M=\lceil C_0 r\exp(C_0 R^2)\rceil$ samples $x_i$. If their
symmetric convex hull misses a point of $L_R$, some facet separates
that point. Almost surely the hull has full dimension, and the facet
plane is determined by $r$ signed samples with distinct indices.
Conditioning on those samples fixes the plane. For either choice of
normal that gives a separating facet, the remaining samples miss the
corresponding cap. The failure probability is at most
\[
 2^{r+1}\binom Mr e^{-\eta(M-r)}<1
\]
for sufficiently large absolute $C_0$, using $\binom Mr\le(eM/r)^r$.
Fix samples giving containment.

Choose one minimizing tree for each $x_i$ in \eqref{eq:dir}.
Then $h_{K_{\F}}(x_i)\lesssim\nu(x_i)\le3\mu$, hence
$h_{K_{\F}}\lesssim\mu$ throughout $L_R$. By homogeneity
\[
 h_{K_{\F}}(x)\lesssim
 \mu\max\{\norm{x}_2/R,\nu(x)/\mu\}.
\]
Average at $G$, use $R\le\sqrt r$ and $\mu\asymp S(T)$, and absorb
rounding of $M$ into the constant.
\end{proof}

\subsection{The polar of one tree on a spherical net}

For the lower bound, we first control how many directions one tree can
handle. Regard a set of vectors as a family of column matrices. In that
case $D(C)=\conv(C-C)$.

\begin{lemma}\label{lem:polar}
Let $F$ be a finite symmetric $1/8$-net of the unit sphere in $\R^s$,
with all points on the sphere. For every admissible tree $\A$ on $F$,
the polar $H=K_\A(F)^\circ$ satisfies
\[
 \rad(H)\le1,\qquad w(H)\lesssim\log(es).
\]
\end{lemma}

\begin{proof}
Since $\conv(F-F)$ contains the unit ball, the root gives the
radius bound. If $u,v$ are in the same level-$j$ cell, then
$2^{j/2}(u-v)\in K_\A(F)$ by the contribution from that cell alone.
Thus $h_H(u-v)\le2^{-j/2}$. This holds also after the tree has reached
singletons. Choosing the first level with $2^{-j/2}\le\eta$ gives,
for $0<\eta\le1$, a set $V\subseteq F$ of at most $\exp(C/\eta^2)$
representatives such that every $u\in F$ has $h_H(u-v)\le\eta$
for some $v\in V$.

We transfer these covers of the net in the support norm to Euclidean
covers of $H$. Fix $x_0\in H$ and $0<t\le1$. For $x\in H$ with
$\norm{x-x_0}_2\le t$ put $y=x-x_0$. If $\norm y_2\le t/4$ approximate
$y$ by zero. Otherwise approximate $y/\norm y_2$ first by $u\in F$ in
Euclidean norm, then by the representative $v$ of $u$ for
$\eta=t/2048$. Since $y\in 2H$ and $u,v$ are unit vectors,
\[
 \left\|y/\norm y_2-v\right\|_2^2
 \le 1/64+4\eta/\norm y_2 < 1/32 .
\]
Round $\norm y_2$ to the nearest multiple of $t/16$ in $[0,t]$.
The corresponding multiple of $v$ is within $t/4$ of $y$.
Translate back by $x_0$ and recenter each nonempty piece at a point
of that piece. We have covered $H\cap(x_0+t\B_s)$ by at most
$\exp(C/t^2)$ balls of radius $t/2$ centered in $H$.

Start at zero with $t=1$ and iterate. At radius $2^{-j}$ the total
number of centers is at most $\exp(C'4^j)$ by the geometric sum.
Successively approximate each point of $H$ by such centers.
The increments at step $j$ have length at most $3\cdot2^{-j}$ and
cardinality at most $\exp(C''4^j)$. Their expected maximum against a
standard Gaussian is $O(1)$ by the Gaussian exponential moment bound.
After $l$ steps the last residual costs at most $2^{-l}\sqrt s$ in
expectation. Taking $l=\lceil\log_2\sqrt s\rceil$ proves the claim.
\end{proof}

\subsection{Rank-one projections}

The polar estimate will be applied separately in many orthogonal blocks.
This keeps the number of labels small relative to the ambient dimension.
A common extra coordinate realizes all the column differences inside
differences of rank-one projections.

\begin{proposition}\label{prop:blocks}
Let $s\ge2$, $1\le b\le17^s$ be integers and $r=bs+1$. There is a family
$T$ of at most $2b\,17^s$ rank-one orthogonal projections on $\R^r$ with
full difference span and $S(T)\asymp1$ such that, for every nonempty
collection $\F$ of $M$ trees,
\begin{equation}\label{eq:block}
 w(K_\F)\gtrsim
 \frac{\sqrt s}{\log(es)+\sqrt{\log(eM)/b}} .
\end{equation}
\end{proposition}

\begin{proof}
Decompose $e_0^\perp$ into $b$ orthogonal blocks of dimension $s$.
In each block choose a symmetric net $F_i$ as in Lemma~\ref{lem:polar}
with $|F_i|\le2\cdot17^s$, by packing and symmetrization. Let
$U=\bigcup_i F_i$, $\alpha=s^{-1/2}$ and set
\[
 P_u=\frac{(e_0+\alpha u)(e_0+\alpha u)^\top}{1+\alpha^2},
 \qquad T=\{P_u:u\in U\}.
\]
The image of $P_u-P_{-u}$ spans $e_0,u$, proving the span assertion.
For a Gaussian $g$, write $g_i$ for its block components,
$g_0=\ip{g}{e_0}$ and $Z_g=\max_i\norm{g_i}_2$. By Gaussian
concentration and the union bound,
$\E Z_g\le\sqrt s+C\sqrt{\log(eb)}$. Hence
\[
 S(T)\le \E (|g_0|+\alpha Z_g)(|h_0|+\alpha Z_h)\lesssim1.
\]
The expected range is $2S(T)$ by symmetry. It dominates the expected
maximum, over $u\in F_1$, of the differences
\[
 g^\top(P_u-P_{-u})h
 =\frac{2\alpha}{1+\alpha^2}\ip{g_0 h_1+h_0 g_1}{u}.
\]
Conditioning on $g_0,h_0$ gives a lower bound of order
$\alpha\sqrt s$ after averaging, since $\conv F_1$ contains a fixed
multiple of the unit ball in that block.

Transfer each selected tree to $U$ via the labels, let $J_\A$ be the
resulting column body in $e_0^\perp$, and put $J=\bigcap_{\A\in\F}J_\A$.
For every $u,v$ the vector $(P_u-P_v)e_0$ equals
$\alpha(u-v)/(1+\alpha^2)$. These vectors and their negatives belong
to the corresponding difference ellipsoids. Therefore
\begin{equation}\label{eq:column}
 K_\F\supseteq\frac{\alpha}{1+\alpha^2}J.
\end{equation}

Restrict a single tree to $F_i$ by discarding empty cells.
The resulting column body lies in $J_\A$, since every path summand
has only been restricted. Thus the projection of $J_\A^\circ$ to block
$i$ lies in the polar from Lemma~\ref{lem:polar}. Summing widths and
summing squared radii gives
\[
 w(J_\A^\circ)\lesssim b\log(es),\qquad
 \rad(J_\A^\circ)\le\sqrt b .
\]
The support of $J^\circ=\conv\bigcup_{\A\in\F}J_\A^\circ$ is the maximum
of these $M$ support functions. Each is $\sqrt b$-Lipschitz.
Gaussian concentration \cite[(2.118)]{Tal} and integration of the
union bound give
\begin{equation}\label{eq:polar-width}
 w(J^\circ)\lesssim b\log(es)+\sqrt{b\log(eM)}.
\end{equation}
For every $x\in e_0^\perp$,
$h_J(x)h_{J^\circ}(x)\ge\norm x_2^2$ by polarity. Taking square
roots, averaging at a standard Gaussian and applying Cauchy--Schwarz
gives $w(J)w(J^\circ)\gtrsim bs$. Equations~\eqref{eq:column}
and \eqref{eq:polar-width} prove \eqref{eq:block}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:count}]
Take $b=17^s$ in Proposition~\ref{prop:blocks}. Then
$|T|\le2b^2\le r^2$. For any fixed $B$, if $w(K_\F)\le B S(T)$
then \eqref{eq:block} forces $\log(eM)\gtrsim_B bs$ for large $s$,
since $\log(es)=o(\sqrt s)$. This proves part~(2).

For the lower bound in part~(3) use $b=1$, $s=r-1$ and
$\log M\ge\log^2(er)$. For the upper bound apply
Proposition~\ref{prop:selection} with $R=c\sqrt{\log M}$ for a
sufficiently small absolute $c>0$. For large $r$ this lies in the
required interval and $Cr\exp(CR^2)\le M$.
For the remaining bounded dimensions, $M\ge r$. Choose $r$ points
in the union of the tree polars maximizing the absolute determinant
in $E$. This determinant is positive. By replacing one column at a
time, each point of the union has coefficients of modulus at most one
in this basis. Hence $K(T)^\circ$ lies in $r$ times the symmetric
convex hull of the chosen points. Retaining their trees costs a factor
at most $r$ in inclusion. The lower bound in bounded dimensions follows
from $K(T)\subseteq K_\F$ and Theorem~\ref{thm:main}.
\end{proof}

\section{Two bodies for all mixed moments}\label{sec:mixed}

The same partitions give information beyond the mean. For a family
$T$ put
\[
 \osc_T(x,y)=\max_{s,t\in T}\ip{x}{(s-t)y}.
\]
We use the range because it preserves translation invariance and is
nonnegative. For a symmetric label set it is twice the absolute maximum.
For general $T$ the absolute maximum is obtained by replacing $T$ by
$T\cup(-T)$ and dividing the range by two.

We will use the classical Gaussian moment estimate
\begin{equation}\label{eq:moment}
 \norm{h_C(G)}_{L^p}\asymp w(C)+\sqrt p\,\rad(C),
 \qquad 1\le p<\infty,
\end{equation}
for a compact symmetric convex $C$. The lower bound follows from the
mean and a point of maximal norm together with its negative. For the
upper bound integrate the Gaussian concentration inequality for $h_C$,
whose Lipschitz constant is $\rad(C)$.

\begin{theorem}\label{thm:mixed}
Put $K=K(T)$ and $D=D(T)$. For all linear maps $A:\R^m\to\R^l$,
independent standard Gaussians $g\in\R^l,\ h\in\R^n$ and all
$1\le p,q<\infty$,
\begin{equation}\label{eq:mixed}
 \begin{aligned}
 \left\|\|\osc_T(A^\top g,h)\|_{L^q_h}\right\|_{L^p_g}
 &\asymp \gamma_2(AK)+\sqrt p\,\rad(AK)\\
 &\quad+\sqrt q\,\gamma_2(AD)+\sqrt{pq}\,\rad(AD).
 \end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
For fixed $x$ apply \eqref{eq:moment} to the convex hull of $F_x-F_x$.
Its width is $2w(F_x)$, while its radius is $h_D(x)$. Thus by
Lemma~\ref{lem:dir},
\begin{equation}\label{eq:inner}
 \|\osc_T(x,h)\|_{L^q_h}\asymp h_{K+\sqrt q\, D}(x).
\end{equation}
Substitute $A^\top g$ and use \eqref{eq:moment} for
$AK+\sqrt q\,AD$. Width is additive under Minkowski addition.
The radius of the sum of two sets containing zero is between the
larger radius and the sum of the radii. Apply \eqref{eq:MM}.
\end{proof}

For $p=q$ the usual iteration of Gaussian estimates gives equivalent
probabilistic expressions \cite[(3)]{ALM}. The split in
\eqref{eq:mixed} distinguishes the two orders of integration. For
example, take the columns $\{\pm e_i:1\le i\le m\}$ and $A=I$.
The range is $2|h|\max_i |g_i|$, so the mixed norm is of order
$\sqrt q\,(\sqrt{\log(em)}+\sqrt p)$.

\begin{corollary}\label{cor:compare}
For two families $T,U$ of the same output dimension, the least
nonnegative constant for domination of the left side of
\eqref{eq:mixed} for $T$ by that for $U$, uniformly in $A,p,q$, is
comparable to the least $C$ such that
\[
 K(T)\subseteq C K(U),\qquad D(T)\subseteq C D(U).
\]
It suffices to test single rows, $p=1$, and $q=1$ or arbitrarily large $q$.
\end{corollary}
\begin{proof}
For a row $A=x^\top$ the outer norm contributes just the absolute first
moment of one standard normal. At $q=1$ the inner mean equals $2w(F_x)$.
For the other test divide \eqref{eq:inner} by $\sqrt q$ and let $q$
tend to infinity in the two bounding inequalities. These tests give the
inclusions up to constants. Conversely the inclusions give pointwise
domination in \eqref{eq:inner}, which persists under the outer norm.
\end{proof}

\section{Iteration in higher orders}\label{sec:higher}

Let $H_1,\ldots,H_d$ be finite-dimensional real Euclidean spaces.
For a finite nonempty $T\subseteq\bigotimes_{i=1}^d H_i$ put
\[
 X_t=\ip{t}{g_1\otimes\cdots\otimes g_d},\qquad
 \osc(X)=\max_t X_t-\min_t X_t,
\]
where the $g_i$ are independent standard Gaussian vectors. Let
$\|\cdot\|_{\mathbf p}$ denote the iterated norm with $L^{p_d}_{g_d}$
innermost and $L^{p_1}_{g_1}$ outermost, where $1\le p_i<\infty$.

\subsection{Geometric coefficients}

Start with the symmetric set $V=T-T$ and process the slots in order
$d,d-1,\ldots,1$. At slot $i$ view $V$ as a finite family of maps
from $H_i$ to $\bigotimes_{j<i} H_j$, with empty tensor product $\R$.
Fix a symmetric polytope $P_i$ between half the unit ball and the unit
ball of $H_i$. Each step gives two possible replacements for $V$.
\begin{description}
\item[Mean.] Take the vertices of $K_{P_i}(V)$ from
Theorem~\ref{thm:main}.
\item[Radius.] Take the vertices of $\conv\bigcup_{v\in V}vP_i$.
\end{description}
Both outputs are symmetric finite sets. For $J\subseteq\{1,\ldots,d\}$
use the radius operation in the slots in $J$ and the mean operation
elsewhere. Write $c_J(T)$ for the largest absolute value in the
resulting scalar set.

\begin{theorem}\label{thm:higher}
For an absolute $C$ and all orders,
\begin{equation}\label{eq:higher}
 C^{-d}\sum_J c_J(T)\prod_{i\in J}\sqrt{p_i}
 \ \le\ \|\osc(X)\|_{\mathbf p}\ \le\
 C^d\sum_J c_J(T)\prod_{i\in J}\sqrt{p_i}.
\end{equation}
In particular for the ordinary mean one may use only $c_\varnothing(T)$,
with a change of the absolute constant, and
$\E\max_t X_t=\frac12\E\osc(X)$.
\end{theorem}
\begin{proof}
At a given slot, hold the remaining tensor $x$ fixed. The incoming
function of $g_i$ is $\max_{v\in V}\ip{x}{v g_i}$. At the first step
this is precisely the range. Since $V$ is symmetric, its Gaussian mean
and the radius of its indexing set are
\[
 w(\{v^\top x:v\in V\}),\qquad \max_{v\in V}\norm{v^\top x}_2.
\]
By Lemma~\ref{lem:dir} and the polytope inclusions these are comparable
to the two outgoing support functions at $x$. The comparison holds for
every $x$ in the remaining tensor space, in particular for a pure tensor
of the remaining Gaussian vectors. By \eqref{eq:moment} the inner norm
is comparable to the first outgoing function plus $\sqrt{p_i}$ times
the second. Both are nonnegative. The remaining mixed norm of their
sum is at most the sum of their norms and at least half that sum.
Inducting on the number of remaining slots proves \eqref{eq:higher}.
For the mean use just the first support at each step. Negating one
Gaussian proves the identity for the expected maximum.
\end{proof}

For a common exponent the expression is a polynomial in $\sqrt p$
with nonnegative geometric coefficients. The order of the slots may
then be chosen freely. The construction gives a version for coefficients
in any real Banach space as well. Given a finite array of such
coefficients, let $F$ be their span. Take a finite symmetric $1/2$-net
of the dual unit ball in dual norm and let $T$ consist of the scalar
arrays obtained by applying those functionals. For each $y\in F$ the
maximum of their evaluations on $y$ is between $\norm y/2$ and
$\norm y$. Apply Theorem~\ref{thm:higher} and divide the range by two.

\subsection{Ranges and absolute maxima for a shared Gaussian}

We recall the classical decoupling step to specify which function of
the scores it controls. See Maas \cite[Theorem 2.1(1)]{Maas} for
Banach-valued symmetric Hermite chaos, with a different normalization,
and \cite[\S5.2]{ALM} for the reduction from general Gaussian
polynomials. The constants below also occur in the Gaussian version
of Kwapie\'n's tetrahedral comparison, as recorded for complex
Gaussians in \cite[(5)]{CMS}. We include the direct argument for
real Wick tensors, allowing repeated indices.

Let $H_i=H$ and
assume the tensors are symmetric. Write
$Y_t(G)=\ip{t}{{:}G^{\otimes d}{:}}$, where the Wick powers are defined by
\[
 \exp(\ip{z}{G}-\norm z_2^2/2)
  =\sum_{j\ge0}\frac{1}{j!}
       \ip{z^{\otimes j}}{{:}G^{\otimes j}{:}} .
\]
\begin{proposition}\label{prop:wick}
For $p\ge1$,
\[
 \frac{d!}{d^{d/2}}\|\osc(X)\|_p
 \le\|\osc(Y)\|_p\le d^{d/2}\|\osc(X)\|_p .
\]
The same bounds hold for the two absolute maxima.
\end{proposition}
\begin{proof}
For $G=d^{-1/2}\sum_i g_i$,
$\E[X_t\mid G]=d^{-d/2}Y_t(G)$. To check this on a pure power
$z^{\otimes d}$, condition $\exp(\sum_i s_i\ip{z}{g_i})$ on $G$.
With $v=d^{-1/2}\sum_i s_i$, the conditional expectation is
\[
 \exp\left(\tfrac12\norm z_2^2\sum_i s_i^2\right)
 \exp\left(v\ip{z}{G}-\tfrac12 v^2\norm z_2^2\right).
\]
Extract the coefficient of $s_1\cdots s_d$ and use spanning by pure powers.
For the converse, independent uniform signs give
\[
 \E_\sigma\left[\Big(\prod_i\sigma_i\Big)
 Y_t\left(d^{-1/2}\sum_i\sigma_i g_i\right)\right]
 = d!\,d^{-d/2}X_t .
\]
Only the top degree with every index occurring once survives. Apply
Jensen's inequality to the $p$th power of the range seminorm in both
identities, using that each fixed signed sum has the standard Gaussian
law after normalization. The absolute maximum is another seminorm,
so the same argument applies.
\end{proof}

For symmetric matrices the coupled scores are
$G^\top tG-\tr t$. Even in this case there is a boundary to the range
argument. For $T=\{-e_i e_i^\top:1\le i\le n\}$ the expected maximum is
$1-\E\min_i G_i^2\le1$, whereas the expected range has order $\log n$.
Thus a one-sided estimate for a shared Gaussian requires additional
information about the sign.

\appendix
\section{Constructing the bodies in one side's dimension}\label{sec:compute}

In this appendix $C\asymset D$ means that $C$ and $D$ lie in absolute
constant dilates of one another. The inputs to the algorithms are listed
explicitly, and $B_{\rm in}$ denotes their total binary encoding length.
All outputs used in numerical estimates can be rational. We use the
least admissible stopping level $L\ge1$ throughout.

\begin{theorem}\label{thm:construct}
Given $T$ with rational entries, one can find symmetric rational point
sets $V,W$ in $E$ and a set $\F$ of admissible trees, all of cardinality
$2^{O(r)}$, such that
\begin{equation}\label{eq:computed}
 \conv V\asymset K(T),\quad \conv W\asymset D(T),\quad
 K(T)\subseteq K_\F\subseteq C K(T).
\end{equation}
The deterministic bit cost is $2^{O(r)}\poly(B_{\rm in})$.
\end{theorem}

The point sets allow repeated evaluation of \eqref{eq:mixed}. Apply
the given map to the sets, estimate $\gamma_2$ on the images and take
their radii. For rational maps and exponents the cost is polynomial
in their bit lengths and in the encoded point sets. The proof has two
steps. We first optimize over partitions for any one direction. Then
we convert the resulting approximate norm evaluation into an explicit
approximation of the polar of its unit ball.

\subsection{A rational finite metric computation}

The following version of the majorizing-measure optimization is useful
for controlling the level budgets and the bit complexity simultaneously.
It follows the measure and rounding approach of \cite{BDOS}.
We use rational thresholds and give the rounding for both metrics
needed below.

\begin{lemma}\label{lem:lp}
Let $d$ be a pseudometric on $N$ labels. Suppose we are given rational
numbers $d(u,v)\le\widehat d(u,v)\le2d(u,v)$ for all pairs.
For $\alpha=1,2$ one can compute a constant-factor estimate of
$\gamma_\alpha(U,d)$ and an admissible tree with cost at most
$C\gamma_\alpha(U,d)$ in time polynomial in the input bit length.
\end{lemma}
\begin{proof}
Let $\widehat\Delta=\max_{u,v}\widehat d(u,v)$ and
$\widehat B(u,t)=\{v:\widehat d(u,v)\le t\}$. Write
$\tau_i=2^{-2^i}$ and $a_i=2^{\lfloor i/\alpha\rfloor}$. On the
probability simplex of the labels solve
\begin{equation}\label{eq:lp}
 \widehat\Delta+
 \min_\lambda\max_{u\in U}
 \sum_{i=0}^{L-1}a_i\int_0^{\widehat\Delta}
     (1-\lambda(\widehat B(u,t))/\tau_i)_+\,dt .
\end{equation}
Each integral is a finite sum with coefficients the successive
differences of sorted distances, including the last interval up to
$\widehat\Delta$. Use one epigraph variable per positive part and a
common upper bound for the sums. This is a rational linear program of
polynomial size, since $2^{L-1}=O(\log(eN))$. We use polynomial-time
solvability of rational linear programming.

Given a minimizing tree in \eqref{eq:gamma}, distribute mass $2^{-j-1}$
uniformly on one representative of each level-$j$ cell for $0\le j<L$,
placing any surplus arbitrarily. Each such cell has measure at least
$2^{-j-1-2^j}\ge\tau_{j+1}$. Thus for $i\ge1$ the integral at $u$
costs at most twice the $d$-diameter of its level-$(i-1)$ cell.
The root term and the zeroth integral cost at most $4\diam_d U$
together. This proves the required upper bound for \eqref{eq:lp}.

For the converse suppose $\widehat\Delta>0$ and take an optimal measure.
Let $s_i(u)$ be the least radius with
$\lambda(\widehat B(u,s_i(u)))\ge\tau_i/2$. The integral for $(u,i)$
is at least $s_i(u)/2$. At fixed $i$ group the centers by the radii in
the intervals
\[
 [0,2^{-2i}\widehat\Delta],\qquad
 (2^{-j-1}\widehat\Delta,2^{-j}\widehat\Delta]\quad(0\le j<2i).
\]
In each group greedily select a maximal disjoint collection of the
balls $\widehat B(u,s_i(u))$. There are at most $2/\tau_i$ selected
balls in each group. Assign each center to a selected ball meeting its
own ball, assigning selected centers to themselves.
The true distance between two centers of intersecting balls is at
most the sum of their rounded radii by the triangle inequality for
$d$. Consequently the cluster of $u$ has $d$-diameter at most
$8(s_i(u)+2^{-2i}\widehat\Delta)$.

At level $i+3$ take the common refinement of all clusterings
through $i$. Its base-two log cardinality is bounded by
\[
 \sum_{j=0}^i(2^j+1+\log_2(2j+1))\le 2^{i+3}.
\]
Take the trivial partition in earlier levels, overriding the entire
construction with singletons from level $L$ on. The shift costs a
constant in \eqref{eq:gamma}, and
$\sum_i2^{i/\alpha}2^{-2i}$ is bounded for both choices of $\alpha$.
The tree therefore has cost bounded by a constant times \eqref{eq:lp}.
For $\widehat\Delta=0$ any admissible tree suffices.
\end{proof}

\subsection{A net from approximate evaluations}

The use of nets for a polar body to obtain polyhedral approximations
is classical. Dadush \cite[\S\S2.2 and 3.1]{Dadush} gives a deterministic
construction using membership or weak membership queries. In the
present application the available evaluations can have a fixed
multiplicative error even at points far from the unit sphere. We
transfer a net in stages starting from a known ellipsoid.

Suppose $\nu$ is a norm in dimension $r$ and that for rational $x$ a
routine returns a rational $f(x)$ with
$\nu(x)\le f(x)\le b\nu(x)$ for some fixed $b\ge2$.
Suppose also that $e$ is the square root of a positive definite rational
quadratic form and $\nu\le e\le L_0\nu$, with $L_0\ge1$.
Round $b,L_0$ up to integer powers of two. We write $B_\nu$ for the unit
ball. The construction uses the triangle inequality only for the true norm.

\begin{lemma}\label{lem:net}
For $\delta=1/8$ a symmetric rational set $Z$ satisfying
\begin{equation}\label{eq:net}
 (1-\delta)B_\nu\subseteq\conv Z\subseteq 2b B_\nu
\end{equation}
can be constructed with at most $(Cb^2)^r$ points and
$2^{O_b(r)}\poly(1+\log L_0,r)$ evaluations. The additional bit cost
is singly exponential in $r$ times a polynomial in the encoded
ellipsoid and $1+\log L_0$ and the maximum length of a returned value.
Query points have polynomial bit length in $r$, the ellipsoid encoding
and $1+\log L_0$.
\end{lemma}
\begin{proof}
Interpolate between the ellipsoid and the desired ball by the norms
\[
 \nu_i=\max\{\nu,2^{-i}e\},\qquad
 0\le i\le\lceil\log_2 L_0\rceil .
\]
For each we have evaluations $f_i$ with the same comparison, by taking
the corresponding maximum with $e$ rounded upwards within factor two.
Maintain a $\delta$-net $Z_i$ of $B_{\nu_i}$ in $\nu_i$ with centers
in $2bB_{\nu_i}$. We describe the transfer first.

Form all candidates $2z+2\delta z'$ for $z,z'\in Z_i$.
Discard those with $f_{i+1}>2b$. Greedily retain a remaining candidate
$y$ if $f_{i+1}(y-v)>\delta/2$ for every previously retained $v$.
Symmetrize the resulting set. For $x\in B_{\nu_{i+1}}$ we have
$x/2\in B_{\nu_i}$. Approximate $x/2$ by $z$, then
$(x-2z)/(2\delta)$ by $z'$ in the old net. The resulting candidate
differs from $x$ by at most $2\delta^2$ in $\nu_i$, hence also in
$\nu_{i+1}$. It passes the first filter. Thinning adds at most
$\delta/2$ to the error. Before symmetrization the retained points
are separated by $\delta/(2b)$ in $\nu_{i+1}$ and are in $2b B_{\nu_{i+1}}$.
The volume bound for a packing proves the cardinality estimate.
The final net gives $B_\nu\subseteq Z+\delta B_\nu$, proving
\eqref{eq:net} by support functions.

For the initial norm $\nu_0=e$, diagonalize the quadratic form by
rational elimination. Round the square roots of the diagonal
coefficients upwards to powers of two, giving rational coordinates
$y$ in which $e(x)\le\norm y_2\le2e(x)$. Use the grid of mesh
$\delta/\lceil\sqrt r\rceil$ inside $3\B_r$ in these coordinates.
Coordinate rounding proves coverage, and all centers have $e\le3$.
The disjoint mesh cubes lie in $4\B_r$, so
$\operatorname{vol}(\B_r)\le(C/\sqrt r)^r$ gives at most $C'^r$
grid points. Enumerate by admissible coordinate prefixes, each of
which can be extended by zeros. The number of prefixes is at most
$r+1$ times the number of points.

In grid coordinates each subsequent stage forms linear combinations
with the fixed coefficients $2$ and $1/4$. A common denominator grows
by at most a factor four per stage, and the maximum absolute coordinate
grows by at most $9/4$. The change of basis and its inverse have
polynomial bit length by the determinant bounds for rational elimination.
These observations prove the bit and evaluation bounds.
\end{proof}

To obtain a point set for $B_\nu^\circ$, apply the lemma to
$h_{\conv Z}$ on the dual space, evaluated by a maximum of rational
linear forms. By \eqref{eq:net},
\[
 (1-\delta)e^*\le h_{\conv Z}\le 2b L_0 e^* ,
\]
where $e^*$ is the dual ellipsoid norm. Thus an initial ellipsoid
is already available. The resulting set has convex hull comparable
in inclusion to $B_\nu^\circ$.

\subsection{The two output polytopes}

\begin{proof}[Proof of Theorem~\ref{thm:construct}]
When $r=0$ use two singleton sets $\{0\}$ and any one tree.
Otherwise work on $E$ with a rational basis. Use first the norm
$\nu(x)=2w(F_x)$, the conditional expected range, and then the norm
$\nu(x)=h_{D(T)}(x)$. Both are bounded below by $\sqrt{2/\pi}$
times the largest projected distance and above by the sum of all
projected distances. With
\[
 e(x)=N\left(\sum_{s,t\in T}\norm{(s-t)^\top x}_2^2\right)^{1/2}
\]
we have $\nu\le e\le 2N^2\nu$ in either case. This is an ellipsoid
norm on $E$ by its definition.

For the first norm, evaluate Lemma~\ref{lem:lp} on the distances of
$F_x$ using the original labels. Round positive square roots of
rationals upwards to dyadic powers. The equality of the two partition
costs in Lemma~\ref{lem:dir} and \eqref{eq:MM} give the comparison
required for Lemma~\ref{lem:net} after multiplying by a fixed integer.
All fixed factors in these routines can be taken to be integer upper
bounds for the corresponding universal inequalities. The second norm
uses just the largest distance. Apply the two successive net constructions
to obtain $V,W$, identifying dual coordinates with vectors of $E$ by
the inverse Gram matrix of the basis. For the first norm the polar
unit ball is $2Q$ by \eqref{eq:Q}, and for the second it is $D(T)$.
This gives the first two comparisons of \eqref{eq:computed}.

For the mean norm retain a tree returned by Lemma~\ref{lem:lp} at
each $z$ of the first net $Z$. At that point its support is at most
$C\nu(z)\le2Cb$. Hence $h_{K_\F}$ is bounded by the same constant on
$\conv Z$. By \eqref{eq:net}, $h_{K_\F}\lesssim\nu$ everywhere.
Lemma~\ref{lem:dir} now proves the last inclusion of \eqref{eq:computed}.
The first round of net queries uses polynomial-size linear programs.
For the second round each evaluation takes a maximum over
$2^{O(r)}$ points of polynomial bit length. The bounds of the two
lemmas give the claimed running time.
\end{proof}

\subsection{Higher orders}

For fixed $d$ the coefficients in \eqref{eq:higher} can be estimated
within factors depending only on $d$ in
\[
 2^{O_d(r_1+\cdots+r_{d-1})}\poly_d(B_{\rm in})
\]
bit operations. Here $r_i$ is the dimension of the span of the mode-$i$
fibres of $T-T$, obtained by fixing all other indices. For a common
exponent one can put the largest span last.

Indeed fix a branch $J$. Replace every geometric mean step by the
actual Gaussian average and every radius step by the supremum over
the unit ball. These operations, carried out from innermost to
outermost, give a number comparable to $c_J(T)$ by monotonicity,
homogeneity and the pointwise comparisons in the proof of
Theorem~\ref{thm:higher}. We approximate the number recursively.
At the outermost remaining slot $i$ freeze its argument at $x$.
The inner operations on the contracted arrays give a seminorm in $x$,
by the triangle inequality and symmetry. For the last slot compute
the mean by Lemma~\ref{lem:lp} and \eqref{eq:MM}, or the radius by
the maximum length. For earlier slots use the recursive evaluation
on the contracted arrays as an approximate norm oracle, rescaling by
a constant depending only on $d$. Obtain a point set for the polar
ball as above and use the same last-slot rule on that set.

For details on the span and conditioning let $P=\prod_{j>i}\dim H_j$,
let $M$ be the number of difference arrays, and let $e_0(x)$ be the
square root of the sum of their squared Hilbert--Schmidt norms after
contraction. The seminorm just described satisfies
\[
 (2/\pi)^{(d-i)/2}\frac{e_0(x)}{\sqrt{MP}}
 \le\nu(x)\le\sqrt P\,e_0(x).
\]
For the lower bound retain one scalar array and its negative, and follow
a largest absolute coordinate. At every step a Gaussian mean of an
absolute linear form dominates $\sqrt{2/\pi}$ times the absolute value
of any coefficient, and a radius dominates that coefficient in modulus.
For the upper bound use Cauchy--Schwarz and
$\E\norm{g_j}_2\le\sqrt{\dim H_j}$.
Thus the kernel is exactly the orthogonal complement of the current
fibre span. On this span we have a rational initial ellipsoid with
polynomial ratio. Zero spans require no recursion. Contractions cannot
enlarge subsequent fibre spans. The number of recursive calls multiplies
along a branch, while the bit lengths of the queried array entries grow
polynomially at each of the fixed number of depths by
Lemma~\ref{lem:net}. There are $2^d$ branches.

\section{Simultaneous row and column reduction}\label{sec:reduction}

Here we prove Theorem~\ref{thm:algorithm}. We can control the two
classical metrics on a residual after removing $k$ dimensions from
each side. The argument exploits the exponential tails of independent
products along a matching of orthogonal directions. The compression in
\cite[Lemma 5.1]{BMMs} is designed to preserve operator separation on
a large subfamily. We keep every label and seek a small residual
diameter.

\subsection{Extracting orthogonal pairs}

For orthogonal projections $P,Q$ on the output and input spaces,
respectively, put
\[
 A_t=Pt,\qquad B_t=(I-P)tQ,\qquad R_t=(I-P)t(I-Q).
\]
Thus $t=A_t+B_t+R_t$. Use $A,B,R$ for the three resulting
families. Write $\Delta_\infty(R)$ and $\Delta_2(R)$ for the
diameters in $d_\infty$ and $d_2$.

\begin{lemma}\label{lem:extract}
For each $k\ge1$ there are $P,Q$ of ranks at most $k$ such that
\begin{equation}\label{eq:res}
 \Delta_\infty(R)\log(ek)\lesssim S(T).
\end{equation}
For rational matrices these projections can be chosen rationally in
polynomial time.
\end{lemma}

\begin{proof}
Start with zero projections. At step $i$ let $\lambda$ be the current
operator diameter of the residuals. If $\lambda=0$ stop. Otherwise
choose unit vectors $u_i,v_i$ in the two complementary spaces and a
pair $s_i,t_i\in T$ with
\[
 |\ip{u_i}{(s_i-t_i)v_i}|\ge\lambda/4.
\]
Enlarge the two spans by these vectors. Stop after $k$ steps at the
latest. The diameters are nonincreasing since each new residual
difference is a two-sided compression of the preceding one.

Suppose the final diameter $\lambda_*$ is positive. We have extracted
$k$ orthonormal vectors on each side. Restricting the two Gaussians to
their spans can only decrease the expected maximum by conditional
Jensen. In the resulting matrices $(\ip{u_i}{t v_j})_{i,j\le k}$ retain
just the diagonal. This also decreases the mean, since taking the
diagonal is averaging conjugation by diagonal sign matrices, and
simultaneous sign changes preserve the joint law of the two Gaussians.
Write $a_{ti}=\ip{u_i}{t v_i}$. Passing to the range gives
\[
 2 S(T)\ \ge\
 \E\max_{s,t}\left|\sum_{i=1}^k(a_{si}-a_{ti})g_i h_i\right|
 \ \ge\ \frac{\lambda_*}{4}\E\max_{i\le k}|g_i h_i|.
\]
Indeed condition on the absolute products, keep the sign of one
largest coordinate and average the other signs. The witnessing pair
for the retained coordinate has a gap at least $\lambda_*/4$.
Use \eqref{eq:products} to get \eqref{eq:res}.

We give the details for rational implementation to avoid assuming
an exact singular vector oracle. For each nonzero residual difference
$M$ with $n$ columns put $s=\lceil\log_2(2n)\rceil$ and try the nonzero
columns $v$ of $(M^\top M)^s$. The maximum squared ratio
$\norm{Mv}_2^2/\norm v_2^2$ is at least
\[
 \frac{\norm{M(M^\top M)^s}_{\HS}^2}
      {\norm{(M^\top M)^s}_{\HS}^2}
 =\frac{\sum_j\theta_j^{2s+1}}{\sum_j\theta_j^{2s}}
 \ge\theta_1/4
\]
for eigenvalues $\theta_1\ge\cdots\ge0$ of $M^\top M$.
Terms below $\theta_1/2$ carry at most half the denominator.
Maximize the ratio over all differences and columns. The directions
of $Mv$ and $v$ are already in the required complements and capture
at least half the current diameter.

Round their unit vectors to Euclidean error at most $1/100$ on a
common dyadic grid of mesh at most $1/(100(m+n))$, using rational
comparisons of squares. Projecting the rounded vectors back to the
complements and normalizing changes the original unit directions by
at most $1/50$ each. The loss in the bilinear form is at most
$2\lambda/50$, leaving the required factor $1/4$.
The enlarged spans are precisely those obtained by appending the
\emph{unprojected} rounded columns. Recompute projections by the Gram
formula on these columns. Their bounded bit lengths, rational
elimination and the logarithmic powering exponent keep the bit lengths
polynomial. There are at most $\min(m,n)$ nonzero steps.
\end{proof}

The logarithm in \eqref{eq:res} is best possible. For
$T=\{0\}\cup\{e_i e_i^\top:1\le i\le4k\}$ we have
$S(T)\asymp\log(ek)$. For any such $P,Q$ some $i$ has
$\norm{Pe_i}_2^2+\norm{Qe_i}_2^2\le1/2$, so its residual has
operator norm at least $1/2$.

\subsection{Cost of the residual}

Use $B^\top=\{B_t^\top:t\in T\}$ and define
\begin{equation}\label{eq:cost}
 \Psi(T,P,Q)=\gamma_2(K(A))+\gamma_2(K(B^\top))
       +\gamma_2(R,d_2)+\gamma_1(R,d_\infty).
\end{equation}
The two matrix families in the first two terms have difference spans
of dimension at most $k$ when $\operatorname{rank}P,\operatorname{rank}Q
\le k$.

\begin{proof}[Proof of Theorem~\ref{thm:algorithm}]
Each of the three means $S(A), S(B), S(R)$ is at most $S(T)$ by
conditioning on the appropriate orthogonal components of the two
independent Gaussians. Conversely $S(T)\le S(A)+S(B)+S(R)$.
Thus Theorem~\ref{thm:main}, invariance under transposition and the
first bound in \eqref{eq:classical} give $S(T)\lesssim\Psi(T,P,Q)$
for any projections.

For the projections in Lemma~\ref{lem:extract}, use trivial partitions
until singletons fit to get
\[
 \gamma_1(R,d_\infty)\lesssim\Delta_\infty(R)\log(eN)
 \lesssim\frac{\log(eN)}{\log(ek)}S(T).
\]
The second bound in \eqref{eq:classical} controls $\gamma_2(R,d_2)$
by the same last expression, since $k\le N$. Apply
Theorem~\ref{thm:main} once more to obtain
\begin{equation}\label{eq:psiratio}
 S(T)\lesssim\Psi(T,P,Q)\lesssim\frac{\log(eN)}{\log(ek)}S(T).
\end{equation}

Use Theorem~\ref{thm:construct} for the first two terms and
Lemma~\ref{lem:lp} on the resulting point sets. Passing between a point
set and its convex hull costs an absolute factor for $\gamma_2$ by
\eqref{eq:MM}. For the last two terms use Lemma~\ref{lem:lp} directly.
To round an operator norm up to a dyadic power, test whether
$2^{2j}I-M^\top M$ is positive semidefinite. For $M\ne0$ the maximum
absolute entry and $\norm M_{\HS}$ bracket the norm, so rational
positive semidefiniteness tests of polynomial bit cost suffice.
Finally multiply the resulting estimate by an absolute integer large
enough to give the upper estimate $U$. For the last assertion of the
theorem fix $q=\lceil1/\eps\rceil$ and take the least integer $k$ with
$k^q\ge N$, using integer comparisons. Then $k\le 1+N^\eps$ and
$\log(eN)/\log(ek)\le q\le 2/\eps$.
\end{proof}

We can determine the worst loss in \eqref{eq:cost} even when the
projections are optimized. Here we use one additional result.
\begin{theorem}\label{thm:sharp}
For $1\le k\le N$, $N\ge2$, with the infimum taken over projections
of ranks at most $k$ and the supremum allowing arbitrary dimensions,
\[
 \sup_{|T|=N}\frac{\inf_{P,Q}\Psi(T,P,Q)}{S(T)}
 \asymp
 \min\left\{\sqrt{\log(eN)},\frac{\log(eN)}{\log(ek)}\right\}.
\]
\end{theorem}
\begin{proof}
By the operator-norm Sudakov theorem of Bednorz, Martynek and Meller
\cite[Theorem 1.1]{BMMs}, an operator-norm $a$-separated finite
family $U$ has $S(U)\gtrsim a\sqrt{\log |U|}$. Apply this to maximal
packings of $R$ to get operator nets at levels $j$ of size at most
$2^{2^j}$ and radius $C S(R)2^{-j/2}$. If $S(R)=0$ the family is a
singleton. Otherwise partition by nearest net points, take successive
common refinements, and shift by one level since
$\sum_{i=0}^j2^i<2^{j+1}$. Use a trivial root and singletons as
soon as permitted. The root diameter is $O(S(R))$ by the two-point
case. Summation gives
$\gamma_1(R,d_\infty)\lesssim S(R)\sqrt{\log(eN)}$.
The second bound in \eqref{eq:classical} again controls the other
residual term. Together with \eqref{eq:psiratio} this proves the upper
bound.

For $k\ge\sqrt N$ the desired lower bound follows from
$S(T)\lesssim\Psi(T,P,Q)$. Assume $k<\sqrt N$ and $N$ large. Put
$b=8k$ and $s=\lceil\sqrt{\log_2 N}\rceil$. Use $b$ disjoint square
blocks of size $s$ on each side, distributing $N$ matrices as evenly
as possible, each supported in its own assigned block. Within each
block choose a $1/2$-separated subset of the operator unit ball of
the required size, omitting zero. This is possible since a maximal
packing covers the ball by translates of the half ball and thus has
at least $2^{s^2}$ points. We have
\[
 S(T)\le \E\max_{i\le b}\norm{g_i}_2\norm{h_i}_2
 \lesssim s+\log(eb)
\]
by Cauchy--Schwarz and concentration of the Gaussian block lengths.

For any allowed $P,Q$, sum the squared Hilbert--Schmidt norms of
their restrictions to each block over the $b$ blocks. The total is
at most $2k$, so on some block the sum is at most $1/4$.
On this block both complementary projections have least singular
value at least $\sqrt{3/4}$. Thus the corresponding distances among
residuals are at least $3/4$ of the initial operator distances, by
applying left inverses to the two restricted embeddings.
The block contains at least $\lfloor N/b\rfloor$ labels. At the last
level whose budget is less than this number, some cell contains a
pair separated by at least $3/8$. The weight of the level is
$\gtrsim\log N$ since $b\le8\sqrt N$. Hence
$\gamma_1(R,d_\infty)\gtrsim\log N$ and the ratio is at least
$c\log N/(\sqrt{\log N}+\log(ek))$. This gives the lower bound.
The remaining bounded $N$ are covered by the general lower estimate.
\end{proof}

\begin{corollary}[Loss from individual increment laws]\label{cor:laws}
Let $T=(t_i)_{i=1}^N$ and $U=(u_i)_{i=1}^N$ be two matrix families,
possibly of different dimensions. If $X_{t_i}-X_{t_j}$ and
$X_{u_i}-X_{u_j}$ agree in law for every pair, then
\[
 S(U)\lesssim\sqrt{\log(eN)}\,S(T).
\]
The order of the factor is sharp even for real symmetric matrices.
\end{corollary}
\begin{proof}
The variance of an increment is the squared Hilbert--Schmidt
distance. The operator distance is the reciprocal of the positive
endpoint of finiteness of the moment generating function, with
$1/\infty=0$. Indeed for real $z$ and a difference $M$ with nonzero
singular values $\sigma_i$, conditioning in singular coordinates gives
\[
 \E\exp(z g^\top M h)=\prod_i(1-z^2\sigma_i^2)^{-1/2}
 \qquad (|z|\norm M_{\op}<1),
\]
with divergence when $|z|\norm M_{\op}\ge1$.
Thus both label metrics agree. The proof of Theorem~\ref{thm:sharp}
with $R=T$ gives
$\gamma_1(T,d_\infty)\lesssim\sqrt{\log(eN)}\,S(T)$.
Apply the second inequality of \eqref{eq:classical} to $T$ and the
first to $U$. The example of Section~\ref{sec:proof} proves sharpness.
\end{proof}

\subsection{Ordinary moments}

Write $G_p(T)$ for the right side of \eqref{eq:mixed} with the
identity map and $q=p$. The same projections as in
Lemma~\ref{lem:extract} give the same factor in \eqref{eq:psiratio}
for all $p\ge1$ if we replace $S(T)$ by $\|\osc_T(g,h)\|_p$ and
$\Psi$ by
\begin{equation}\label{eq:pmethod}
 G_p(A)+G_p(B^\top)+\gamma_2(R,d_2)+\gamma_1(R,d_\infty)
 +\sqrt p\,\Delta_2(R)+p\Delta_\infty(R).
\end{equation}
Indeed each projected range contracts in $L^p$ by conditional Jensen.
The two chaining terms were already bounded in \eqref{eq:psiratio}.
For a single difference $M$, conditioning and \eqref{eq:moment} give
\begin{equation}\label{eq:single}
 \|g^\top M h\|_p\asymp
 \sqrt p\,\norm M_{\HS}+p\norm M_{\op}.
\end{equation}
Thus the two diameter terms are controlled by the residual range in
$L^p$, and hence by the original range.

To bound the residual range from above, take common refinements of
near-minimizing diameter trees for the two metrics, shifted by one
level. Start at $l=\lfloor\log_2 p\rfloor$ with one representative per
cell and a fixed base point. By \eqref{eq:single} the $L^p$ norm of the
largest absolute difference of scores from the base among those
representatives is $O(\sqrt p\,\Delta_2(R)+p\Delta_\infty(R))$,
since $(2^{2^l})^{1/p}\le2$.

For each edge to a finer level $j>l$ divide the absolute score increment
between representatives by
\[
 2^{j/2}\diam_{d_2}(\text{parent})+
 2^j\diam_{d_\infty}(\text{parent}),
\]
omitting zero denominators. The maximum of all ratios has bounded
$L^p$ norm. Indeed for $u\ge1$ apply Markov's inequality with moment
$4u2^j$ and \eqref{eq:single} at a threshold $Cu$ times the denominator.
With $C$ large the probability per edge is at most $\exp(-4u2^j)$.
Summing over at most $2^{2^j}$ edges at level $j$ and over $j>l$
gives a tail bounded by $C'\exp(-c u p)$.
Telescope along paths and double for the range. The sums of the
denominators along each path are bounded by an absolute constant
times the sum of the two chaining terms, since the shift and the move
to the parent each cost only a constant. Finally the original range
is at most the sum of the three projected ranges. This proves the
assertion for \eqref{eq:pmethod}.

\end{document}